\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor}
\usepackage[hmargin=1.38in,vmargin=1.17in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\e}{\mathrm e}
\newcommand{\dif}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\pair}[2]{\mathcal B\bigl(#1,#2\bigr)}

\newcommand{\Lcase}{\mathrm{L}}
\newcommand{\Scase}{\mathrm{S}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cen}{\mathbf c}
\newcommand{\caps}{\mathcal A}
\newcommand{\grad}{\nabla}

\newcommand{\MM}{\mathcal M}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hess}{Hess}

\newcommand{\leanAbstract}{The counting estimates have been formally verified in Lean.}

\newcommand{\leanSection}{%
\section{Formal verification}\label{sec:lean}
The accompanying Lean~4 development uses Lean~4.36.0 and
Mathlib~4.36.0. In the namespace \texttt{NearTransversals},
\texttt{theorem\_one} proves Theorem~\ref{thm:main}, including a common
constant and order threshold for the two families, the relative errors
and the two bounds after division by the factorial factors.
The specialisation to $n-1$ and the resulting Latin existence statement
are \texttt{near\_estimate} and \texttt{near\_existence}.
The two estimates of Theorem~\ref{thm:weighted} are
\texttt{weighted\_all\_sizes} and \texttt{weighted\_refined}, with
separate existential constants and thresholds. Both allow zero entries.

Here is how the quantifiers and normalisations in the formal
statements correspond to the asymptotic notation. Counts are taken
on the finite type of $n$ indices, and the objects are universally
quantified after the constants and order threshold have been chosen.
Each Steiner block is an unordered three-element set. The passage
to ordered triples accounts for its six possible orders, both in
the normalisation and in the calculation of the correction. Weighted partial diagonals are sets of triples with injective
coordinate projections, and their weights are products. The refined
statements multiply the error bound by $A_{n,k}$ or $B_{n,k}$
instead of dividing the count. These positive factors give the
two forms of the same inequality. The $O(n^{-1}+n^{1-h/2})$
formulation at fixed $h$ follows immediately from the piecewise
bound encoded in the formal statements.

The formal proofs use the same coefficient pairing, deformation of the
Gaussian integral, stationary projections and estimates averaged over
orders of exposure. They work with explicit bounds, extract homogeneous
components by finite sums over roots of unity and prove the deformation
identity by integration by parts. The computation of the main
exponential in the code uses a recurrence for the signed contributions
of disjoint supports. Here we sum over their component sizes directly.
The development certifies the stated conclusions. The intermediate
estimates and choices of constants in the two proofs can differ.

The short deletion argument in Corollary~\ref{cor:deletion} is a
paper deduction. The verified counting estimates exclude the last
size in each family, including $\lfloor n/3\rfloor$ when $3\nmid n$.
They concern sums over all choices of uncovered vertices. They give no
numerical threshold for the order. The weighted statement concerns
partial diagonals in dimension three only.}

\newcommand{\aiSection}{%
\section*{Use of artificial intelligence}
The author directed this work. Astra~6.3 and Neon were used to
develop the mathematical ideas and proofs. Astra~6.3, used through Codex, wrote the
Lean formalisation, the exposition and the accompanying code, and did mathematical checks and
literature searches. Separate agents using Astra~6.3 reviewed the mathematical arguments, audited the
formal statements and proofs, and reviewed the manuscript. Claude Opus~5.6 (Anthropic) was used for
a further literature search and a last check of the formal statements. No human
expert has reviewed the proof.}

\pdftrailerid{}
\hypersetup{pdftitle={Counting partial transversals in Latin squares and matchings in Steiner triple systems},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}
\title[Partial transversals and Steiner matchings]{Counting partial transversals in Latin squares\\and matchings in Steiner triple systems}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $(n)_r=n!/(n-r)!$. In every Latin square of order $n$ the number
of partial transversals of size $k<n$ is
\(
 (n)_k^3\exp(-k^2/(2n^2))/(k!\,n^k)
\)
up to a relative error $O(n^{-1/2})$. In every Steiner triple system
on $n$ points the corresponding estimate for matchings of size
$k<\lfloor n/3\rfloor$ is
\(
 (n)_{3k}\exp(2k/n-3k^2/n^2)/(k!(6n)^k).
\)
The estimates are uniform in the object and the size. The error is
$O(n^{-1})$ when at least four vertices are uncovered, counting rows,
columns and symbols separately. The Latin estimate extends to nonnegative
three-dimensional arrays with all line sums equal to one, with a
correction depending on the sum of squares of the entries.
\leanAbstract
\end{abstract}
\maketitle

\section{Introduction}

How much can the number of partial transversals of a given size vary
from one Latin square to another? At full size even existence can
depend on the square. For example, in the addition table of a cyclic
group of even order a transversal would give two copies of the sum
of the group elements equal to one copy. That sum is the unique
element of order two. At size $n-1$, however, the ratio of the counts in any
two squares tends to one. The same holds for matchings in Steiner
triple systems one triple short of the integer bound.

A Latin square $L$ of order $n$ has each of $n$ symbols once in each
row and once in each column. Write $T_k(L)$ for the number of
\emph{sets} of $k$ cells with distinct rows, distinct columns and
distinct symbols. A Steiner triple system $S$ on $n$ points is a set
of triples of distinct points in which every pair of points lies in
exactly one triple. Write $M_k(S)$ for the number of sets of $k$
pairwise disjoint triples. Both counts at $k=0$ are one. Put
\[
  (n)_r=\frac{n!}{(n-r)!},\qquad
  A_{n,k}=\frac{(n)_k^3}{k!\,n^k},\qquad
  B_{n,k}=\frac{(n)_{3k}}{k!(6n)^k}.
\]

\begin{maintheorem}\label{thm:main}
As $n\to\infty$, uniformly in the square or system and in the indicated
integer $k$,
\begin{align}
 T_k(L)&=A_{n,k}\exp\left(-\frac{k^2}{2n^2}\right)
              (1+O(n^{-1/2})), &&0\le k<n,\label{eq:latin}\\
 M_k(S)&=B_{n,k}\exp\left(\frac{2k}{n}-\frac{3k^2}{n^2}\right)
              (1+O(n^{-1/2})), &&0\le k<\lfloor n/3\rfloor.
 \label{eq:steiner}
\end{align}
More precisely, let $h=3(n-k)$ in \eqref{eq:latin} and $h=n-3k$
in \eqref{eq:steiner}. After division by $A_{n,k}$ or $B_{n,k}$,
the absolute error in approximating the ratio by the displayed
exponential is
\begin{equation}\label{eq:rate}
 O\bigl(\Delta(n,h)\bigr),\qquad
 \Delta(n,h)=
 \begin{cases}
 n^{-1/2} & h=3,\\
 n^{-1}   & h\ge4 .
 \end{cases}
\end{equation}
One constant and one order threshold suffice for all these bounds.
In particular the error in the ratio is $O(n^{-1}+n^{1-h/2})$
for each fixed $h\ge3$.
\end{maintheorem}

The integer $h$ counts uncovered vertices if the rows, columns and
symbols of a Latin square are regarded as three disjoint vertex
classes. The restriction on $k$ in \eqref{eq:steiner} excludes
$\lfloor n/3\rfloor$ even when $n$ is not divisible by three.
All the displayed exponentials are bounded above and bounded away
from zero, so \eqref{eq:rate} also gives an improved relative error
for $h\ge4$.

\subsection{Comparison with earlier work}
Tang and Zhao \cite[Theorems~1.1--1.3]{TZ} obtained the leading terms
for counts at specified sizes. Their comparison quantities are
$A_{n,k}$ and
\[
 B'_{n,k}=\frac{(n)_{3k}}{6^k k!(n-2)^k}
         = B_{n,k}\exp\left(\frac{2k}{n}+O(n^{-1})\right).
\]
These are the expected counts in the independent-edge models with
edge probabilities $1/n$ and $1/(n-2)$, respectively. Their bounds
on the logarithms of the ratios are $O(k^3/n^2)$ up to one third
of the integer bound, already giving relative asymptotics for
$k=o(n^{2/3})$. For sizes at least a fixed proportion $\xi>0$
of the bound and strictly below it, they give
$O_\xi(n^{1-c})$ for some absolute $c>0$.

Lee \cite[Theorem~1.6 and Corollaries~2.2 and~2.4]{Lee} obtained
the leading behaviour of the matching partition function and of
the sums over sizes. In particular, writing $d=(n-1)/2$ for the
degree in a Steiner triple system, the logarithms of the total
counts are
\begin{align*}
 \log\sum_k T_k(L)&=n(\log n-2)+(3+o(1))n^{2/3},\\
 \log\sum_k M_k(S)&=\tfrac n3(\log d-2)+(1+o(1))n d^{-1/3}.
\end{align*}
The sizes contributing most to these sums have order $n^{2/3}$
uncovered vertices. The estimates here concern individual
coefficients, down to a bounded number of uncovered vertices.

Our contribution is the correction to the leading terms, the error
bound and its uniformity. For example, if $k/n\to t>0$ through
the allowed sizes, the limiting ratios to the two independent-edge
counts are $\exp(-t^2/2)$ and $\exp(-3t^2)$. In the second comparison
the linear term in the exponent of \eqref{eq:steiner} is already in
$B'_{n,k}$. The formula is most sensitive at the last allowed size.
For instance,
\[
 T_{n-1}(L)=(1+O(n^{-1/2}))\,\e^{-1/2}
                  \frac{n^2(n!)^2}{n^n}.
\]

\subsection{Consequences and range}
Positivity at $k=n-1$ gives the known existence of a partial
transversal of that size in every sufficiently large Latin square.
Likewise every sufficiently large Steiner triple system has a
matching of size $\lfloor n/3\rfloor-1$. These are results of
Montgomery \cite[Theorems~1.2 and~1.6]{Montgomery}. For the second,
$\lceil(n-4)/3\rceil=\lfloor n/3\rfloor-1$ at the admissible orders.
We do not use the existence theorems in the proof.

There is also a useful comparison with the full-size problem under
a mixing assumption. Eberhard, Manners and Mrazovi\'c
\cite[Theorem~1.2]{EMM} obtained
$(\e^{-1/2}+o(1))(n!)^2/n^n$ for full transversals in Latin squares
satisfying their spectral condition. Their proof decomposes a
multilinear expression by orthogonal projections and treats low
degrees separately \cite[Section~2]{EMM}. The factor $\e^{-1/2}$
also appears here as the limit of the Latin correction when
$k/n\to1$. We allow every square by expanding around a family of
directions and using the missing cells to control all but one.
At full size we record only the following upper bounds.

\begin{maincorollary}\label{cor:deletion}
For every Latin square, and for every Steiner triple system with
$3\mid n$, respectively,
\begin{align*}
 T_n(L)&\le(1+O(n^{-1/2}))\,n\e^{-1/2}\frac{(n!)^2}{n^n},\\
 M_{n/3}(S)&\le(1+O(n^{-1/2}))\,n\e^{1/3}
                \frac{n!}{(n/3)!(6n)^{n/3}} .
\end{align*}
\end{maincorollary}
\begin{proof}
Delete one edge. The uncovered vertices determine the only possible
completion, so $nT_n\le T_{n-1}$ and $(n/3)M_{n/3}\le M_{n/3-1}$.
Substitution in Theorem~\ref{thm:main} gives the bounds.
\end{proof}

\subsection{A weighted form}
Let $X_1,X_2,X_3$ be disjoint sets of size $n$. Call a nonnegative
real array $\theta$ on $X_1\times X_2\times X_3$ \emph{polystochastic}
if fixing any two coordinates and summing over the third gives one.
A partial diagonal of size $k$ is a set of $k$ triples with no
coordinate reused. Write
\[
  P_k(\theta)=\sum_{\substack{D\text{ partial diagonal}\\ |D|=k}}
                 \prod_{t\in D}\theta(t),
 \qquad
  \kappa=\frac{1}{n^2}\sum_t\theta(t)^2 .
\]
Thus $1/n\le\kappa\le1$ by Cauchy--Schwarz and $\theta\le1$.
For the indicator of the graph of a Latin square, $\kappa=1$ and
$P_k=T_k$.

\begin{maintheorem}\label{thm:weighted}
For every polystochastic three-dimensional array, uniformly for
$0\le k<n$,
\begin{align*}
 P_k(\theta)&= A_{n,k}\exp\left(-\frac{\kappa k^2}{2n^2}\right)
                                  (1+O(n^{-1/2})),\\
 \frac{P_k(\theta)}{A_{n,k}} &=
 \exp\left(-\frac{\kappa k^2}{2n^2}\right)+
                      O\bigl(\Delta(n,3(n-k))\bigr).
\end{align*}
\end{maintheorem}
Zero entries are allowed. For the constant array $1/n$ the ratio
on the second line is exactly one, in agreement with the stated
precision since $\kappa=1/n$.

\subsection{Idea of the proof}
We use two features of the distribution $\theta/n^2$. Its marginals
on pairs are uniform, and two independent samples agree with
probability $\kappa/n^2$. The first property controls a trilinear
form on the unit spheres. The second determines the correction.
For a Steiner system we complete each pair of distinct points to
its triple and each pair $(x,x)$ to $(x,x,x)$. This puts both
problems in the same setting. The added diagonal triples will produce
the linear term of the Steiner exponent.

We write the desired ratio as a Gaussian pairing of two polynomials.
Near equality in the trilinear norm bound confines the possible large
values to neighbourhoods of at most $2n$ stationary directions.
A deformation of the Gaussian integral shows that only low degrees
orthogonal to these directions matter. The deformation is needed
because a pointwise loss on the unit sphere can otherwise be offset
by a factor exponential in the dimension. A separate coefficient
extraction keeps this argument uniform even when $k$ is small.

At the constant direction the leading terms in the resulting
expansion come from disjoint pairs of rows with the same
three-element support, and in the Steiner case from single diagonal
triples as well. In particular two orders of the same Steiner block
give the same support. Each pair carries a minus sign. At every
other direction selected for the expansion the mean in each
coordinate class vanishes. An uncovered vertex then contributes a linear factor
orthogonal to the direction. Each such factor saves a power
$n^{-1/2}$ after summation, up to four factors, enough even after
summing over the directions. This explains the two rates in
\eqref{eq:rate} and the restriction on the sizes.

Sections~\ref{sec:pairing}--\ref{sec:projection} perform the
localisation. Section~\ref{sec:words} gives the exact local expansion.
We control it by exposing triples in random order in
Sections~\ref{sec:collision}--\ref{sec:constant}. The last step in
Section~\ref{sec:finish} puts the estimates together.

\section{The coefficient pairing}\label{sec:pairing}

We give a joint proof of Theorem~\ref{thm:weighted} and the Steiner
part of Theorem~\ref{thm:main}. Denote these settings by $\Lcase$
and $\Scase$, respectively. A \emph{slot} is one of the three
arguments of a trilinear form. A \emph{block} is a set of variables.
There are three blocks in $\Lcase$ and just one in $\Scase$, where
we substitute the same variables into all three slots. Call the
indices of the variables \emph{letters}. Letters from different
blocks are always different.

\subsection{The two distributions}
In $\Lcase$ we retain the array $\theta$ of Theorem~\ref{thm:weighted}.
In $\Scase$ the slots all use the point set of $S$. Define $\theta$
to be one on the six orders of each triple of $S$ and on each
$(x,x,x)$, and zero otherwise. The array is symmetric. Each line
has sum one, since a pair of different points has a unique completion
and a pair of equal points has just the added diagonal completion.
In both settings
\[
 p(x,y,z)=\theta(x,y,z)/n^2
\]
is a probability distribution with uniform marginals on pairs.
In $\Scase$ the number of triples in $S$ is $n(n-1)/6$ by counting
pairs, so $n$ is zero or one modulo three.

Write $b$ for the number of blocks and $a=3/b$ for the number of
slots per block. Set $m=\lfloor n/a\rfloor$ and $e=n-am$. Thus
\begin{equation}\label{eq:parameters}
\begin{array}{c|ccccc}
 &b&a&m&e&h\\ \hline
 \Lcase&3&1&n&0&3(n-k)\\
 \Scase&1&3&\lfloor n/3\rfloor&0\text{ or }1&n-3k .
\end{array}
\end{equation}
We will use $h=b(n-ak)$, $bn=3m+e$ and, for $m\ge1$, $bn\le4m$.
A free letter means an independent uniform draw in one block.
There are $n-ak$ such draws per block.

\subsection{Polynomials}
Each block is a Euclidean space $\C^n$ with inner product antilinear
in the first variable. For independent slot vectors define
\[
  \Lambda(v_1,v_2,v_3)=
   n^{3/2}\E_p (v_1)_x(v_2)_y(v_3)_z
  =\frac{1}{\sqrt n}\sum_{x,y,z}\theta(x,y,z)(v_1)_x(v_2)_y(v_3)_z .
\]
When a variable denotes a vector on the full space $\C^{bn}$, its
block restrictions are understood. Write $F(z)$ for $\Lambda$ applied
to the respective blocks of $z$, with all arguments equal to $z$ in
$\Scase$. For a letter $x$ put $Z_x=\sqrt n\,z_x$.
For block $i$ define
\[
 \cen_i=n^{-1/2}(1,\ldots,1),\qquad
 \ell_i(z)=\ip{\cen_i}{z_i}=\frac1n\sum_{x\text{ in }i}Z_x .
\]
Here and below a block subscript on a vector denotes restriction to
the entire block. Put
\begin{equation}\label{eq:polynomials}
 U=\prod_{i=1}^b\ell_i^a,\qquad
 L_0=\prod_{i=1}^b\ell_i^e,\qquad
 Q=\prod_x Z_x,\qquad G_k= F^k U^{m-k} L_0.
\end{equation}
In particular $G_k$ and $Q$ have degree $n$ in each block. The test
$Q$ has modulus at most one on the product of unit spheres, by the
arithmetic--geometric mean inequality in each block.

For such polynomials use the pairing
\begin{equation}\label{eq:Bdef}
 \pair{G}{P}=\frac{1}{\pi^{bn}(n!)^b}
     \int_{\C^{bn}}G(z)\overline{P(z)}\e^{-\norm{z}^2}\,\dif z ,
\end{equation}
where $\dif z$ is Lebesgue measure on the underlying real space.
It is invariant under simultaneous unitary substitutions within
blocks. Separate rotations in each coordinate give orthogonality of
distinct monomials. A monomial $z^\nu$ pairs with itself to give
$\prod_x\nu_x!/(n!)^b$, by polar integration in one complex variable.
In particular $\pair{G}{Q}$ only reads the coefficient in which
every letter occurs once.

\begin{lemma}\label{lem:read}
For every $0\le k\le m$ we have
\[
 \pair{G_k}{Q}=
 \begin{cases}
 P_k(\theta)/A_{n,k}&\text{in }\Lcase,\\
 M_k(S)/B_{n,k}&\text{in }\Scase .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Draw $k$ independent ordered triples with law $p$, then draw the
free letters. The expected product of all the $Z$'s drawn is $G_k$.
The pairing of such a product with $Q$ is zero unless every letter
occurs once, in which case it is $(n^n/n!)^b$.

The probability of no repetition before the free draws is
$k!P_k(\theta)/n^{2k}$ in $\Lcase$. In $\Scase$ the event rules
out the added diagonal triples, and the probability is
$k!6^k M_k(S)/n^{2k}$, allowing every ordering of both the triples
and their points. For each injective realisation of those $k$ draws,
there are $(n-ak)!$ orders of the remaining letters per block.
The proportion of free draws completing that realisation is
\[
 \left(\frac{(n-ak)!}{n^{n-ak}}\right)^b .
\]
Multiplication gives the asserted ratios. If there is no injective
realisation of the first $k$ draws, both the coefficient and the
count are zero. The same computation covers the empty list at $k=0$.
\end{proof}

\subsection{Two checks on the normalisation}
It is instructive to count just two rows of a weighted array.
Let the triples be independently distributed according to $p$, and
let $E_i$ be agreement in slot $i$. The one- and two-slot marginals
give $\PP(E_i)=1/n$ and $\PP(E_i\cap E_j)=1/n^2$ for $i\ne j$.
Agreement in all three slots has probability
\[
  \sum_t p(t)^2=\frac{\kappa}{n^2}.
\]
Thus the no-repetition probability is
$1-3/n+(3-\kappa)/n^2$. For two fully independent uniform triples
it would be $(1-1/n)^3$. Dividing as in Lemma~\ref{lem:read} gives,
for $n\ge2$,
\[
 \frac{P_2(\theta)}{A_{n,2}}
 =1-\frac{\kappa-1/n}{n^2(1-1/n)^3}.
\]
The two-slot marginals have removed everything except the chance
of a complete coincidence, relative to the independent model.
For $k$ of order $n$ there are order $n^2$ potential pairs of rows,
so a coincidence of probability of order $n^{-2}$ can have an
order-one effect. We will need control of intersections of these
events to justify exponentiating the pair contribution.

For one Steiner row, the probability of passing the injectivity
test is $1-1/n$, since the only failures are the added diagonal
triples. For three uniform letters it is $(1-1/n)(1-2/n)$. Hence
\[
 \frac{M_1(S)}{B_{n,1}}=\frac1{1-2/n}\quad(n\ge3).
\]
This check explains why adding the diagonal triples can be convenient
even though no matching uses them. It recovers the first-order
linear term in the logarithm with the normalisation $B_{n,k}$.
These fixed-size calculations illustrate the choice of parameters.
The error estimates below do not require the asymptotic formula to
resolve terms of order $n^{-2}$ at fixed $k$.

\subsection{Three contraction bounds}
Fixing one argument of $\Lambda$ at $v$ gives a matrix of
Hilbert--Schmidt norm at most $\norm v$. For example, in the first
slot we obtain
\begin{equation}\label{eq:contract}
 \frac1n\sum_{y,z}\left|\sum_x\theta(x,y,z)v_x\right|^2
 \le \frac1n\sum_{x,y,z}\theta(x,y,z)|v_x|^2
 =\norm v^2 .
\end{equation}
The inequality uses a line sum and the equality uses a one-coordinate
marginal. The three resulting linear maps from vectors to matrices
are often called the flattenings of the tensor. In particular
$|\Lambda(v_1,v_2,v_3)|\le\prod_i\norm{v_i}$. Equality holds at the
constant unit vectors. The product of the three constant linear
forms in independent slots, whose substitution gives $U$, satisfies
the same bounds. We will apply \eqref{eq:contract} also to linear
combinations of these tensors whose coefficients have sum of
moduli at most one.

\section{Directions of large value}\label{sec:directions}

Why can large values away from the constant direction matter even
for a partial count? In the addition table on $\mathbb Z/n\mathbb Z$,
write $\chi_j(x)=\exp(2\pi\mathrm i jx/n)$ for $0\le j<n$.
The three unit vectors
\[
 n^{-1/2}\chi_j,\quad n^{-1/2}\chi_j,\quad
 n^{-1/2}\overline{\chi_j}
\]
give value one in the trilinear form, since
$\chi_j(x)\chi_j(y)\overline{\chi_j(x+y)}=1$.
For different $j$ the vectors are orthogonal in every slot by the
geometric sum formula. Thus even a list consisting of mutually
orthogonal directions of value one can have size $n$. An error
bound for just one of these directions has to allow for summation
over the rest.

We need a short list of directions around which to expand.
Individual coordinates of these directions can have different moduli,
and some can vanish. We keep track of their deviations from constant
modulus without dividing by any coordinate.

Here we number the three slots cyclically. We work with unit vectors
$u=(u_1,u_2,u_3)$, subject to $u_1=u_2=u_3$ in $\Scase$.
For the duration of this section write $F(u)=\Lambda(u_1,u_2,u_3)$.
Put $a_x=\sqrt n\,u_{i,x}$ for a letter in slot $i$. The use of a
subscript distinguishes this amplitude from the integer $a$ in
\eqref{eq:parameters}. A direction is \emph{stationary of value
$\lambda$} if $\lambda$ is real and positive and
\begin{equation}\label{eq:stationary}
 \frac1n\sum_{y,z}\theta(x,y,z)a_y a_z=\lambda\overline{a_x}
 \quad\text{for all }x,
\end{equation}
with the equations in the other two slots as well. These equations
imply $F(u)=\lambda$. The constant direction $\cen$ is stationary
of value one.

\begin{proposition}\label{prop:cover}
Let $0<\eps\le10^{-4}$. There is a set $\caps$ of at most $2n$
stationary directions of values $\lambda\ge1-\eps$ with the
following properties.
\begin{enumerate}
\item It contains $\cen$. For $u\ne v$ in $\caps$,
$|\ip{u_i}{v_i}|\le12\eps$ in every slot. Each $u\ne\cen$ has
mean zero in every slot.
\item If $|F(v)|\ge1-\eps$ for a tuple of unit vectors as above,
some $u\in\caps$ satisfies
\[
 1-|\ip{u_i}{v_i}|^2\le256\eps\quad\text{in every slot}.
\]
\item At a direction of value $\lambda$, put $\tau=1-\lambda$ and
$D_x=\bigl||a_x|^2-1\bigr|$. Then
\begin{equation}\label{eq:defect}
 |a_x|\le1/\lambda,\qquad
 |a_x|^2\le1+4\tau,\qquad
 0\le D_x\le3,\qquad \sum_xD_x\le24n\tau ,
\end{equation}
where the sum counts letters in the actual blocks.
\end{enumerate}
\end{proposition}

\begin{proof}
For a triple $t=(t_1,t_2,t_3)$ form the vectors
\[
 X_i(u)_t=\sqrt{\theta(t)/n}\,\overline{u_{i,t_i}},
 \qquad
 Y_i(u)_t=\sqrt{\theta(t)}\,u_{i+1,t_{i+1}}u_{i+2,t_{i+2}} .
\]
They have norm one by the marginal conditions, and
$\ip{X_i(u)}{Y_i(u)}=F(u)$. If $r_i=|\ip{u_i}{v_i}|$, the moduli of
the corresponding inner products for $X_i$ and $Y_i$ are $r_i$
and $r_{i+1}r_{i+2}$.

\smallskip\noindent
\emph{Locating a maximum.}
For unit vectors the minimum distance after multiplying one by a
complex scalar of modulus one is $D(r)=\sqrt{2-2r}$, where $r$ is
the modulus of their inner product. This is a distance on complex
lines, by minimising over the phases in the ordinary triangle
inequality. We use this distance before choosing phases for
stationarity. If both $|F(u)|$ and $|F(v)|$ are at least $1-\eps$,
the path from $Y_i(u)$ through $X_i(u),X_i(v)$ to $Y_i(v)$ gives
\begin{equation}\label{eq:chord}
 D(r_{i+1}r_{i+2})\le D(r_i)+2\sqrt{2\eps}.
\end{equation}
Choose $i$ attaining $r=\max_j r_j$. If $r\ge24/25$, the left side
is at least $D(r^2)=\sqrt{1+r}\,D(r)\ge(7/5)D(r)$.
Thus $D(r)\le5\sqrt{2\eps}$ and, by \eqref{eq:chord},
$D(r_j)\le7\sqrt{2\eps}\le10\sqrt\eps$ for all $j$.

Fix $v$ of large value. Maximise $\Re F(u)$ on the compact set
given by the unit constraints and $|\ip{u_1}{v_1}|\ge24/25$,
retaining equality of the three slots in $\Scase$. A common phase
rotation of $v$ makes $F$ real and positive, so the maximum is
at least $1-\eps$. It is interior to the last inequality, since
$10\sqrt\eps<D(24/25)$. Write $\lambda$ for the maximum.
Locally, by normalising each vector,
\[
 \Re\Lambda(w_1,w_2,w_3)\le\lambda\prod_i\norm{w_i},
\]
with equality at $u$. Differentiate in a real coordinate direction
and in its multiple by $\mathrm i$. The derivative of the product
of norms in direction $d$ is $\sum_i\Re\ip{u_i}{d_i}$.
This gives \eqref{eq:stationary}. In $\Scase$ take the same variation
in all slots and cancel the factor three using symmetry.
We have found a stationary direction within $10\sqrt\eps$ in each
projective distance.

\smallskip\noindent
\emph{Comparing stationary directions.}
Equation~\eqref{eq:stationary} says precisely that
\[
 Y_i(u)=\lambda_u X_i(u)+R_i(u),\qquad
 R_i(u)\perp\{X_i(w):w_i\in\C^n\},\qquad
 \norm{R_i(u)}^2=1-\lambda_u^2 .
\]
Indeed the orthogonality follows on collecting the terms with
$t_i=x$. For two such stationary directions of value at least
$1-\eps$ this gives
\[
 (1-\eps)^2 r_i\le r_{i+1}r_{i+2}+2\eps,\qquad
 r_i\le r_{i+1}r_{i+2}+6\eps .
\]
Consequently $r(1-r)\le6\eps$. If $r>12\eps$ then $r>1/2$,
$r\ge1-12\eps$ and every $r_i\ge1-18\eps$. In this case all
three projective distances are at most $6\sqrt\eps$.

\smallskip\noindent
\emph{Bounding the number of directions.}
Consider any finite family of $J$ such stationary directions with
$r_i\le12\eps$ for every distinct pair and every $i$. Let $G_i$
be the sum of the squared moduli of the entries in the Gram matrix
in slot $i$. By the rank bound and Cauchy--Schwarz,
$G_i\ge J^2/n$. The Gram matrix of the $Y_i$ is the sum of the
Gram matrices of the $\lambda_u X_i(u)$ and of the $R_i(u)$.
For positive semidefinite matrices $A,B$ we have $\tr(AB)\ge0$,
so $\tr((A+B)^2)\ge\tr(A^2)$. It follows that
\[
 (1-\eps)^4 G_i\le
 \sum_{u,v}|\ip{u_{i+1}}{v_{i+1}}|^2|\ip{u_{i+2}}{v_{i+2}}|^2
 \le J+(12\eps)^2G_{i+1}.
\]
Taking $i$ maximising $G_i$ gives $J^2/n\le2J$.

Start with $\cen$ and extend to a maximal such family $\caps$.
Any stationary maximum found above is within $6\sqrt\eps$ of a
family member in each slot, by maximality and the comparison.
The triangle inequality now gives $16\sqrt\eps$ for the original
$v$. Since $1-r_i^2\le D(r_i)^2$, this proves the covering bound.

\smallskip\noindent
\emph{Means and amplitudes.}
Let $\mu_i$ be the mean of the $a_x$ in slot $i$. Averaging
\eqref{eq:stationary} gives
$\lambda\overline{\mu_i}=\mu_{i+1}\mu_{i+2}$.
Either all the means vanish or all have modulus $\lambda$.
Separation from $\cen$ excludes the latter for every other member
of $\caps$.

Finally, conditional on a fixed first letter, each other letter
is uniform. Cauchy--Schwarz in \eqref{eq:stationary} gives
$\lambda |a_x|\le1$. For $\lambda\ge3/4$,
$\lambda^{-2}\le1+4(1-\lambda)$. In each block the signed sum of
$|a_x|^2-1$ is zero, so the sum of the absolute deviations is twice
the sum of the positive deviations, at most $8n\tau$. There are
at most three blocks.
\end{proof}

\section{Localisation of the Gaussian pairing}\label{sec:local}

We next prove the analytic estimate that lets us discard the part of
the test lying away from the directions found in
Proposition~\ref{prop:cover}. We state it for a cubic $H$ obtained,
as in Section~\ref{sec:pairing}, by substituting the blocks into a
trilinear form satisfying the three bounds \eqref{eq:contract}.
Here the bounds mean that the matrix obtained on fixing any slot at
$v$ has Hilbert--Schmidt norm at most $\norm v$. In $\Scase$ we
assume the trilinear form is cyclically invariant. The form need
not have positive coefficients.

\begin{proposition}\label{prop:local}
Fix $0<\delta<1$. Suppose that $P$ is a holomorphic polynomial,
homogeneous of degree $n$ in each block, and satisfies, on the product of unit spheres,
\begin{equation}\label{eq:testsmall}
 |P|\le C,\qquad
 |P|\le C(1-\delta)^m\quad\text{wherever }|H|\ge1-\delta .
\end{equation}
For $m$ sufficiently large in terms of $\delta$ alone,
\[
 \left|\pair{H^m L_0}{P}\right|
       \le C C_\delta(1-\delta/4)^m .
\]
Here $C$ may depend on $n$, and $C_\delta$ depends only on $\delta$.
\end{proposition}

The idea is to move the conjugate variables in the Gaussian integral.
We split $z=x+p$ so that substituting $x$ into any slot gives
a matrix of small operator norm. We can then evaluate $H$ at a
point close to $p$, with a controlled additive error. The Gaussian
pays for the length of $p$. A trace estimate on the change of
variables is essential because there are order $m$ coordinates.

For perspective, take $C=1$ in $\Lcase$. Even the bound
$|G(z)\overline{P(z)}|\le\prod_i\norm{z_i}^{2n}$ would give an
exponentially large answer in \eqref{eq:Bdef}. In one block the
integral of that radial majorant, with the corresponding
normalisation, is
\[
 \frac{1}{\pi^n n!}\int_{\C^n}\norm z^{2n}\e^{-\norm z^2}\,\dif z
      =\frac{(2n-1)!}{n!(n-1)!}.
\]
Indeed the radial integral relative to its value for the constant
function is the ratio of the two gamma integrals of integer orders
$2n$ and $n$. Even a factor $(1-\delta)^n$ cannot compensate for
this ratio when $\delta$ is small. We therefore preserve cancellation
in the integral until we have moved the arguments of the two
polynomials apart.

\subsection{A single cyclic tensor}
Let $D=bn$ and equip $\C^D$ with the direct sum norm. There is a
cyclically invariant trilinear form $T$ on this space satisfying
the same three contraction bounds and
\begin{equation}\label{eq:cyclic}
 H(z)=T(z,z,z)/b,\qquad
 |H(z)|\le A\norm z^3,\qquad A=b^{-3/2}.
\end{equation}
In $\Scase$ take the given form. In $\Lcase$, if the given form is
$K$, take
\[
 T(u,v,w)=K(u_1,v_2,w_3)+K(v_1,w_2,u_3)+K(w_1,u_2,v_3).
\]
Fixing $u$, the three resulting matrices occupy disjoint rectangles.
Their squared Hilbert--Schmidt norms sum to at most
$\sum_i\norm{u_i}^2$. Cyclic symmetry gives the other bounds.
The inequality for $H$ follows by bounding it by the product of the
three block norms in $\Lcase$ and applying the arithmetic--geometric
mean inequality.

By homogeneity, for each $w$ we can choose $\gamma\in[0,1]$ with
\begin{equation}\label{eq:gamma}
 \gamma |H(w)|\le (1-\delta)A\norm w^3,\qquad
 |P(w)|\le C(\gamma A\norm w^3)^m\norm w^e .
\end{equation}
In fact, if no block vanishes, normalise the blocks separately.
Take $\gamma=1-\delta$ when the normalised cubic has modulus at least
$1-\delta$, and $\gamma=1$ otherwise. Both $H$ and $P$ vanish if a
block vanishes. We used $n=am+e$ and the fact that $e=1$ is possible
only in the one-block case.

\subsection{A convex quartic}
Let $M(x)$ be the matrix with
$T(x,y,v)=y^{\mathsf T} M(x) v$. Besides $\norm{M(x)}_{\HS}\le\norm x$,
the two other contractions say that, for $B_i=M(\mathbf e_i)$,
\begin{equation}\label{eq:fibres}
 \sum_i B_i^* B_i\le I,\qquad \sum_i B_i B_i^*\le I.
\end{equation}
Indeed, testing on a vector is just summing the squares in the
remaining two slots, with conjugation of the vector if needed.
All gradients and Hessians below refer to the real Euclidean structure
$\Re\ip{\cdot}{\cdot}$. Define
\[
 f(x)=\tfrac14\tr\big((M(x)^*M(x))^2\big).
\]
For $M=M(x)$ and $B=M(v)$, two differentiations along $v$ give
\begin{align}
 \dif^2 f(x)[v,v]
  &=\tfrac12\norm{M^*B+B^*M}_{\HS}^2+\norm{BM^*}_{\HS}^2
       \notag\\
  &\le2\norm{M^*B}_{\HS}^2+\norm{BM^*}_{\HS}^2 .
 \label{eq:quartic}
\end{align}
The first line proves convexity. Summing the second over the real
orthonormal basis $\mathbf e_i,\mathrm i\mathbf e_i$ and using
\eqref{eq:fibres} gives
\begin{equation}\label{eq:trace}
 0\le \tr_{\R}\Hess f(x)\le6\norm{M(x)}_{\HS}^2\le6\norm x^2 .
\end{equation}
For instance $\sum_i\norm{M^*B_i}_{\HS}^2
=\tr(M^*(\sum_i B_i B_i^*)M)$.

For $c>0$ let $x=x(z)$ minimise
$\norm{z-x}^2/2+c f(x)$ and set $p=p(z)=z-x$. The minimum exists
by coercivity and is unique by strict convexity. Thus
\[
 p=c\grad f(x),\qquad \Re\ip{x}{p}=4c f(x)\ge0,
 \qquad \norm x,\norm p\le\norm z .
\]
The middle identity follows from homogeneity. The implicit function
theorem applied to $x+c\grad f(x)=z$ gives a smooth map, since with
$B=c\Hess f(x)$ the derivative in $x$ is $I+B\ge I$. Hence
\begin{align}
 0\le Dp&=I-(I+B)^{-1}\le I,\qquad Dp\le B,\notag\\
 \tr_{\R} Dp&\le6c\norm z^2,\qquad
 c\norm{M(x)}_{\op}^4\le4c f(x)\le\norm z^2 .
 \label{eq:prox}
\end{align}
These estimates simultaneously control the volume change and
the cubic error.

\subsection{Deforming the integral}
Take $0<s\le1$ and put
\[
 w=p+s z,\qquad w_t=(1-t)z+tw\quad(0\le t\le1).
\]
The following identity holds for any $G,P$ in \eqref{eq:Bdef}.
With $\partial w/\partial z$ denoting the complex-linear part
of the real derivative, it reads
\begin{equation}\label{eq:contour}
 \pair{G}{P}=\frac{1}{\pi^D(n!)^b}
 \int_{\C^D}G(z)\overline{P(w)}
     \exp\left(-\sum_j z_j\overline{w_j}\right)
     \overline{\det_{\C}\!\left(\frac{\partial w}{\partial z}\right)}
       \,\dif z .
\end{equation}

To see this, write $P^*$ for the polynomial with conjugated
coefficients. The holomorphic form of top degree
\[
 G(z)P^*(\zeta)\exp(-\textstyle\sum_j z_j\zeta_j)\,
    \dif z_1\wedge\cdots\wedge\dif z_D\wedge
    \dif\zeta_1\wedge\cdots\wedge\dif\zeta_D
\]
on $\C^{2D}$ is closed. Pull it back by
$(t,z)\mapsto(z,\overline{w_t(z)})$ on $[0,1]$ times a ball.
On each end only the $\dif\bar z$ parts in $\dif\zeta$ survive.
Their determinant is the conjugate determinant in \eqref{eq:contour},
and the constant converting the remaining form to real volume is
the same at both ends. On the lateral boundary,
$\Re\ip{w_t}{z}\ge s\norm z^2$, since
$\Re\ip pz\ge\norm p^2$. The spatial derivatives of $w_t$ are
bounded by \eqref{eq:prox}, and its time derivative has norm
$O(\norm z)$. Thus the boundary integral tends to zero as the radius
grows, by a polynomial times $\exp(-s\norm z^2)$ in fixed dimension.
Stokes' theorem proves the identity.

Let $J$ denote multiplication by $\mathrm i$. The complex-linear
part of $Dp$ is $(Dp+J^{-1}DpJ)/2$. It is positive semidefinite
and its complex trace is at most the real trace in \eqref{eq:prox}.
Bounding each eigenvalue factor by $1+t\le\e^t$ gives
\begin{equation}\label{eq:jac}
 \left|\det_{\C}\left(\frac{\partial w}{\partial z}\right)\right|
 \le s^D\exp(6c\norm z^2/s),\qquad
 \Re\ip wz\ge s\norm z^2+\norm p^2 .
\end{equation}

\subsection{The radial bound}
We now fix the parameters. Let
\[
 \rho=\delta/100,\quad E=\e^3(9/\rho)^3,\quad
 \eta=\min\{1,\delta/(84E)\}.
\]
Having fixed these constants independently of $m$, put
\[
 d=\sqrt{3m},\qquad s=\eta^2,\qquad c=\frac{1}{\eta^{14}d^2}.
\]
Write $V=d+\norm p+\eta\norm z$. By \eqref{eq:prox},
\[
 \norm{M(x)}_{\op}^2\le\eta^7 d\norm z\le\eta^6 V^2 .
\]
Replacing $z$ by $p$ in one slot of $T$ changes its value by at most
$\eta^3 V\norm z^2\le\eta V^3$ if the other slots contain either
$z$ or $p$. Here we use cyclic invariance. To replace $p$ by $w$
instead, use $\norm{w-p}\le\eta V$, $\norm w,\norm p\le V$
and the original contraction. Telescoping in all three slots yields
\[
 |H(z)-H(w)|\le6\eta V^3 .
\]
Use \eqref{eq:gamma} at $w$. Since $1/A\le6$ and
$|\norm w^6-\norm p^6|\le6\eta V^6$, we obtain
\begin{equation}\label{eq:radial}
 \gamma |H(z)| A\norm w^3
 \le A^2\big((1-\delta)\norm p^6+42\eta V^6\big).
\end{equation}
This compares the two factors inside the same integral, even
when $p$ is small.

Put $r=\norm p/d$ and $t=\eta\norm z/d$. For all $r,t\ge0$,
\begin{align*}
 r^6\exp(3-3r^2-3\rho t^2)&\le1,\\
 (1+r+t)^6\exp(3-3r^2-3\rho t^2)&\le E.
\end{align*}
The first follows from $u\le\e^{u-1}$ at $u=r^2$.
For the second use
$(1+r+t)^2\le(3/\rho)(1+r^2+\rho t^2)$ and $1+u\le\e^u$.
Also the elementary factorial bound $l!\ge(l/\e)^l$ gives
\begin{equation}\label{eq:fact}
 (n!)^b\ge\big(A^2 d^6\e^{-3}\big)^m ,
\end{equation}
since $A^2d^6=(am)^3$ and $ab=3$.
Combining \eqref{eq:gamma}, \eqref{eq:radial} and \eqref{eq:fact}
we get
\begin{multline}\label{eq:paid}
 \frac{|H(z)|^m |P(w)|}{(n!)^b}
       \exp(-\norm p^2-\rho s\norm z^2)\\
 \le C\norm w^e(1-\delta+42\eta E)^m
 \le C\norm w^e(1-\delta/2)^m .
\end{multline}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Use \eqref{eq:contour} with $G=H^m L_0$. The extra factor
$\norm w^e |L_0(z)|$ is one if $e=0$ and at most
$2\norm z^2$ if $e=1$. In either case it is bounded by
$(1+2/(\rho s))\exp(\rho s\norm z^2)$. Take $m\ge 2/(\rho\eta^{18})$,
so that $6c/s\le\rho s$. By \eqref{eq:jac} and \eqref{eq:paid} the
remaining Gaussian integral is bounded by
\[
 \int_{\C^D}(s/\pi)^D \exp(-(1-3\rho)s\norm z^2)\,\dif z
      =(1-3\rho)^{-D}.
\]
As $D\le4m$ and $(1-3\rho)^4\ge1-12\rho$,
$(1-\delta/2)^m(1-3\rho)^{-D}\le(1-\delta/4)^m$.
This proves the assertion with $C_\delta=1+2/(\rho s)$.
\end{proof}

\section{Projections and extraction at every size}\label{sec:projection}

Fix $0<\alpha\le1/100$ for the moment, let
$\eps=\alpha/10^8$ and put $q=\lfloor\alpha n\rfloor$.
The final choice of $\alpha$ will be absolute and independent of $n$.
Take $\caps$ from Proposition~\ref{prop:cover}. For $u\in\caps$,
decompose each block as $z_i=z_i^\parallel+z_i^\perp$, where
$z_i^\parallel=u_i\ip{u_i}{z_i}$. In $\Scase$ there is just one such
decomposition. Let $\Pi_u P$ be the sum of terms in $P$ of degree
at most $q$ in $z_i^\perp$ for every $i$. To make the definition
independent of coordinates, expand
\[
 P\big((z_i^\parallel+t_i z_i^\perp)_{1\le i\le b}\big)
\]
in powers of the $t_i$, keep degrees between zero and $q$ in each,
then set every $t_i$ to one.

The decomposition by these degrees is orthogonal for the pairing
\eqref{eq:Bdef}. Indeed multiplication of $z_i^\perp$ by an arbitrary
phase is unitary and changes a degree $j$ term by the $j$th power
of that phase. Different degrees therefore pair to zero. In
particular
\begin{equation}\label{eq:selfadjoint}
 \pair{G}{\Pi_u Q}=\pair{\Pi_u G}{Q}.
\end{equation}
We will use
\[
 Q_{\mathrm{rem}}=Q-\sum_{u\in\caps}\Pi_u Q.
\]
No mutual orthogonality of projections for different $u$ is required.

\begin{lemma}\label{lem:test}
On the product of unit spheres,
\[
 |Q_{\mathrm{rem}}|\le C_n,\qquad
 C_n=(4+2n)(n+1)^3.
\]
If $|F|\ge1-\eps$ or $|U|\ge1-\eps$, then
\[
 |Q_{\mathrm{rem}}|\le C_n\exp(-\alpha n/2).
\]
\end{lemma}
\begin{proof}
For phases $t_i$, each block retains norm one in the definition
of $\Pi_u$. The bound on $Q$ and the coefficient formula on circles
give a bound of one for every multidegree. There are at most
$(n+1)^b$ of them for each $u$. This proves the first assertion.

For one unit block let $z=x+y$ with $x\perp y$. On the circle
$|t|=\e$ the product of the scaled coordinates in that block satisfies
\[
 \prod_{l=1}^n|\sqrt n(tx_l+y_l)|
 \le \exp\left(\frac n2(\norm{tx+y}^2-1)\right)
 \le \exp(4n\norm x^2).
\]
This follows from the arithmetic--geometric mean inequality and
$1+v\le\e^v$. Thus if $\norm x^2\le\alpha/8$, a coefficient of
degree $j\ge\alpha n$ in the $x$ direction is bounded by
$\exp(-j+4n\norm x^2)\le\exp(-\alpha n/2)$.
The argument applies also to a multidegree by keeping the radii
in the other blocks equal to one.

If $|F|\ge1-\eps$, Proposition~\ref{prop:cover} gives $u$ with
$\norm{z_i^\perp}^2\le256\eps$ in all blocks. If $|U|\ge1-\eps$,
take $u=\cen$, since every $|\ell_i|\ge1-\eps$. These bounds put
the perpendicular component below the required squared norm.
Every term of $Q-\Pi_u Q$ has a perpendicular degree $>q$ in
some block. For $v\ne u$, in contrast,
\[
 |\ip{v_i}{z_i}|^2\le2\big((12\eps)^2+256\eps\big)\le\alpha/8 .
\]
Each degree retained in $\Pi_v Q$ has degree at least $n-q\ge\alpha n$
in the parallel component for $v$. Apply the same estimate with
$x$ now the parallel component, using homogeneity in the block.
Summing the coefficient bounds gives the assertion.
\end{proof}

\begin{proposition}\label{prop:expansion}
For fixed $\alpha$ as above there is $c_\alpha>0$ such that
uniformly for $0\le k\le m$,
\begin{equation}\label{eq:local-sum}
 \pair{G_k}{Q}=\sum_{u\in\caps}\pair{\Pi_u G_k}{Q}
                 +O_\alpha(\exp(-c_\alpha n)).
\end{equation}
\end{proposition}
\begin{proof}
For a complex parameter $\zeta$ consider first the polynomial
\[
 J(\zeta)=\pair{(F+\zeta U)^mL_0}{Q_{\mathrm{rem}}}.
\]
On a circle of radius $r$ put $H=(F+\zeta U)/(1+r)$.
This normalisation is constant on that circle. The three
flattenings of the associated form are contractions by
\eqref{eq:contract}. If $|H|\ge1-\eps$ on the product of spheres,
then at least one of $|F|,|U|$ is at least $1-\eps$.
Since $\exp(-\alpha n/2)\le(1-\eps)^m$, Lemma~\ref{lem:test}
and Proposition~\ref{prop:local} give
\[
 |J(\zeta)|\le (1+r)^m C_n C_\eps(1-\eps/4)^m .
\]

Let $l=m-k$. The coefficient of $\zeta^l$ in $J$ is
$\binom ml\pair{G_k}{Q_{\mathrm{rem}}}$. For $l>0$ take
$r=l/(m-l+1)$. The ratio of consecutive terms
$\binom mi r^i$ is $r(m-i)/(i+1)$, so the term at $l$ is maximal,
tied with that at $l-1$. Thus
$(1+r)^m\le(m+1)\binom ml r^l$, also when $l=m$.
Cauchy's bound for the coefficient now gives
\[
 \left|\pair{G_k}{Q_{\mathrm{rem}}}\right|
 \le(m+1)C_n C_\eps(1-\eps/4)^m .
\]
For $l=0$ evaluate at zero. This proves \eqref{eq:local-sum}
by \eqref{eq:selfadjoint}, since $m\ge n/4$ for the orders under
consideration.
\end{proof}

\subsection{What remains to estimate}
For the rest of the proof write
\[
  \mathcal S_u(k)=\pair{\Pi_u G_k}{Q}.
\]
The decomposition separates the analysis into two requirements.
For $u\ne\cen$ it suffices to show
\begin{equation}\label{eq:target-away}
 |\mathcal S_u(k)|\le C n^{-\min(h,4)/2}.
\end{equation}
Indeed, even $2n$ times this bound is of order $\Delta(n,h)$
when $h\ge3$. At the centre we need
\begin{equation}\label{eq:target-centre}
 \left|\mathcal S_{\cen}(k)-
        \exp\left(a_0 k/n-b_0 k^2/(2n^2)\right)\right|\le C/n ,
\end{equation}
with $(a_0,b_0)=(0,\kappa)$ or $(2,6)$. All constants here may
depend on the eventual absolute choice of $\alpha$. Neither
requirement asks for a relative estimate for an individual
$\mathcal S_u(k)$, which can even vanish. The relative estimate
will follow at the end from the positive lower bound for the
exponential in \eqref{eq:target-centre}.

There is a useful asymmetry between these requirements. At
$u\ne\cen$ the scalar $F(u)^k$ might already be small, but a
bound that uses just this scalar gives no saving when $F(u)=1$.
At $\cen$ we must evaluate the terms with their signs to recover
the exponential. For both purposes we will use the same local
expansion and the same estimates for intersections of rows.

Everything to this point allows $k=m$. The strict inequality will
enter in bounding the terms indexed by $u\ne\cen$ on the right
of \eqref{eq:local-sum}.

\section{The local expansion}\label{sec:words}

We calculate the summand at one $u\in\caps$. We will expand it as
a sum over lists of letters, called words. The coefficient of a word
depends on multiplicities in each block. This will let us work with
the coincidences in a list of independent draws.

\subsection{Rows of the expansion}
Keep the notation $a_x,\lambda,\tau,D_x$ of
Proposition~\ref{prop:cover}. In a block put
\[
 V_i=\ip{u_i}{z_i}=\frac1n\sum_{x\text{ in }i}\overline{a_x}Z_x,
 \qquad R_x=Z_x-a_xV_i .
\]
Thus $\sum_{x\text{ in }i}\overline{a_x}R_x=0$. In formulae indexed
by slots in $\Scase$ all the $V_i$ are the same linear form.
Substitute $Z_x=a_xV_i+R_x$ into $F$. The term with no $R$ is
$\lambda V_1V_2V_3$. Terms with just one $R$ vanish by
\eqref{eq:stationary}. The term with $R$ in the first two slots is
\begin{equation}\label{eq:two-slot}
 V_3\sum_{x,y}\frac{B_{12}(x,y)}{n^2}R_xR_y,\qquad
 B_{12}(x,y)=\sum_z\theta(x,y,z)a_z-\lambda\overline{a_xa_y}.
\end{equation}
Subtracting the second term in $B_{12}$ has no effect, by the
orthogonality of the $R$'s. The other two choices are given by
permutation. The term with three $R$'s is
$\sum_{x,y,z}p(x,y,z)R_xR_yR_z$.

There is useful smallness in \eqref{eq:two-slot}. With
$C_{xy}=\sum_z\theta(x,y,z)a_z$, Jensen's inequality and the
marginals give $\sum_{x,y}|C_{xy}|^2\le n^2$. The matrix
$(\overline{a_x a_y})_{xy}$ has squared norm $n^2$ and inner product
$\sum_{x,y} a_xa_y C_{xy}=\lambda n^2$ with $C$. Consequently
\begin{equation}\label{eq:pairlaw}
 |B_{12}(x,y)|\le6,\quad
 \frac1{n^2}\sum_{x,y}|B_{12}(x,y)|^2\le1-\lambda^2,\quad
 \frac1{n^2}\sum_{x,y}|B_{12}(x,y)|\le\sqrt{2\tau}.
\end{equation}
The pointwise bound uses $|a_x|\le2$. At $\cen$ all three pair
matrices vanish.

Choose $j$ of the $k$ factors $F$ to contribute terms with $R$'s.
For each chosen factor select one of the three pairs or the triple.
Call the selected positions an \emph{active row}. The other $k-j$
factors together contribute the scalar $\lambda^{k-j}$ and parallel
forms. If $u\ne\cen$, its means vanish and
$\ell_i=n^{-1}\sum_{x\text{ in }i}R_x$. This gives $h$ additional
\emph{free rows}, each with just one position. If $u=\cen$, in
contrast, $\ell_i=V_i$, so there are no free rows.

A fixed list of row types specifies a product of weights over
assignments of letters to the rows. A triple has weight $p(x,y,z)$,
a pair has weight $B_{il}(x,y)/n^2$ and a free row has weight $1/n$.
Write $N$ for the number of rows and $l_i$ for the total number of
positions in block $i$. There are at most $3N$ positions. The
substitution and the definition of $\Pi_u$ give the following exact
rule.
\begin{enumerate}
\item Keep the list if $l_i\le q$ for every block. Otherwise discard it.
\item Multiply $\binom{k}{j}\lambda^{k-j}$ by the sum over all assignments
of the product of their row weights times the pairing with $Q$ of
\begin{equation}\label{eq:word}
 \prod_{i=1}^b
   \left(V_i^{n-l_i}\prod_{x\text{ in }i}R_x^{d_x}\right),
\end{equation}
where $d_x$ counts the occurrences of $x$ among the assigned letters.
\item Sum over all lists of types and $0\le j\le k$.
\end{enumerate}
Indeed every missing position of an active row gives a parallel
factor, and each summand in a fixed list has the same perpendicular
degrees. The factor $\binom{k}{j}$ specifies the active rows. The
three choices of pair are retained separately even in $\Scase$.

For clarity, fix the order of the free rows once and for all,
block by block. Let $\sigma$ denote the ordered list of $j$ active
types followed by these free rows if present. Only the active types
vary in the sum over lists. For an assignment
$f$, let $\omega_{\sigma,i}(f_i)$ be its $i$th row weight,
and let $\Phi_\sigma(f)$ denote the pairing in \eqref{eq:word}.
Writing $\mathcal D_j(u)$ for the lists which pass the cut-off, the
rule just proved is
\begin{equation}\label{eq:local-exact}
 \pair{\Pi_u G_k}{Q}=
 \sum_{j=0}^k\binom{k}{j}\lambda^{k-j}
 \sum_{\sigma\in\mathcal D_j(u)}\ \sum_f
       \Phi_\sigma(f)\prod_{i=1}^{N}\omega_{\sigma,i}(f_i).
\end{equation}
In $\Lcase$, for example, if the active types are $(1,2)$,
$(1,3)$ and $(1,2,3)$, their contributions to $(l_1,l_2,l_3)$
are $(3,2,2)$ in total. At a nonconstant direction we add $n-k$
to each of these degrees. At the constant direction this particular
list has weight zero because of the two pairs. The cut-off depends
only on the types and the direction, never on the assignment $f$.
This allows us to sum over all letters of a row without an additional
restriction during the upper bounds.

\subsection{Reading a word}
The pairing in \eqref{eq:word} factors over blocks. In the next
lemma work in a single block with $l$ positions and omit its index.
Use a formal indeterminate $v$ and the linear functional on
polynomials of degree at most $n$ given by
\[
 \MM(v^r)=\frac{n^r}{(n)_r}\quad(0\le r\le n).
\]

\begin{lemma}\label{lem:word}
The pairing of $V^{n-l}\prod_x R_x^{d_x}$ with the block test
$\prod_x Z_x$, with normalisation $\pi^n n!$ in the denominator,
equals
\begin{equation}\label{eq:readword}
 \MM\left(\prod_x
   \bigl((-a_x)^{d_x}\overline{a_x}
          +d_x(-a_x)^{d_x-1}v\bigr)\right),
\end{equation}
where the second term is omitted for $d_x=0$.
\end{lemma}
\begin{proof}
Expand each $R_x=Z_x-a_xV$ and let $I$ be the set of positions
at which $Z_x$ was retained. If the letters in $I$ repeat, this
term pairs to zero. Otherwise put $r=|I|$ and let $Y$ be their
set of letters. The other $n-r$ letters must be supplied by
$V^{n-r}$ in any of $(n-r)!$ orders. By the monomial calculation
after \eqref{eq:Bdef}, the contribution is
\[
 \frac{n^n}{n!}\frac{(n-r)!}{n^{n-r}}
    \prod_{\text{positions outside }I}(-a_x)
    \prod_{x\notin Y}\overline{a_x}.
\]
The scalar is $\MM(v^r)$. For each $x$, either no occurrence was
retained or exactly one of its $d_x$ occurrences was retained.
These are the two terms in its factor in \eqref{eq:readword}.
\end{proof}

In particular the factor of a letter occurring exactly once is
$v-|a_x|^2$. We call such a letter \emph{isolated}. To see the cancellation
in this formula, suppose temporarily that $|a_x|=1$ throughout
a block. One position in that block then gives zero upon reading,
since $\MM(v-1)=0$. Two positions with distinct letters give
\[
 \MM((v-1)^2)\prod_{x\text{ absent}}\overline{a_x}
     =\frac1{n-1}\prod_{x\text{ absent}}\overline{a_x}.
\]
Two occurrences of the same letter $x$ give the factor
$a_x(1-2v)$ instead, whose reading has modulus one. Thus an
estimate based on isolated letters must also estimate how often
letters coincide. For general amplitudes we use the decomposition
$v-|a_x|^2=(v-1)+(1-|a_x|^2)$ and sum the deviations using
\eqref{eq:defect}.

When $a_x=0$
the formula still holds, including for letters absent from the word.
This point matters for stationary directions that need not have
constant modulus.

\subsection{Centred moments and isolated letters}
For a retained list with $N>0$, set $\beta=\sqrt{N/n}$. Since
$N\le\sum_i l_i\le3q$, we can and will take $\alpha$ small enough
that $\beta\le1/16$. Define $m_r=\MM((v-1)^r)$. For every polynomial
$P$ of degree less than $n$,
\[
 n\MM((v-1)P)=\MM(v^2P')
\]
by checking monomials. Thus $m_0=1$, $m_1=0$ and
\begin{equation}\label{eq:moments}
 (n-r+1)m_r=(r-1)(m_{r-2}+2m_{r-1})\qquad (2\le r\le n).
\end{equation}
For $r\le3N$ the ratio $(r-1)/(n-r+1)$ is at most $6\beta^2$.
Induction in \eqref{eq:moments} gives
\begin{equation}\label{eq:momentBd}
 0\le m_r\le(24\beta^2)^{\lceil r/2\rceil}.
\end{equation}
For odd $r$ the two preceding exponents are equal, and for even
$r$ the coefficient after factoring out the smaller power is at
most $6\beta^2(1+48\beta^2)\le24\beta^2$.

Let $\Phi$ denote the product of the readings \eqref{eq:readword}
over all blocks of a word. At $\cen$ let $\Phi_0$ denote the product
obtained by evaluating all the polynomials at $v=1$ before applying
any functional.

\begin{lemma}\label{lem:amplitude}
Let $I$ be the set of isolated letters of a word, and $s_0=|I|$.
For any stationary direction in $\caps$,
\begin{equation}\label{eq:amplitude}
 |\Phi|\le 2^{24N}\prod_{x\in I}(\beta+D_x).
\end{equation}
At $\cen$ we have the stronger bounds
\begin{equation}\label{eq:parity}
 |\Phi|\le 2^{24N}\beta^{2\lceil s_0/2\rceil},
 \qquad |\Phi-\Phi_0|\le 2^{24N}\beta^2 .
\end{equation}
\end{lemma}
\begin{proof}
In a block with $r$ distinct letters present, the product of
$|a_x|$ over absent letters is at most
$(n/(n-r))^{(n-r)/2}\le\e^{r/2}$ by the arithmetic--geometric
mean inequality, with the empty product interpreted as one.
For $d_x=d\ge2$ the sum of absolute coefficients of the factor in
\eqref{eq:readword}, written in $v-1$, is at most
$2^{d-1}(4+2d)\le8^d$. By \eqref{eq:momentBd} we can bound the
functional on a polynomial by summing absolute coefficients with
each power $(v-1)^j$ weighted by $(5\beta)^j$. These weights are
multiplicative and $5\beta<1$. A singleton factor therefore costs
at most $D_x+5\beta$. Multiplying and using $\sum_i l_i\le3N$
proves \eqref{eq:amplitude}.

At $\cen$ every singleton factor is exactly $v-1$. Each monomial
that occurs therefore has total centred degree at least $s_0$.
The sum of the ceilings of half the degrees across the blocks is
at least $\lceil s_0/2\rceil$. Use \eqref{eq:momentBd} and the
same coefficient bounds. For the second estimate, evaluation at
one keeps just the constant term. Every monomial of positive total
centred degree has product of moments at most $24\beta^2$. The
factor $2^{24N}$ absorbs these constants in both estimates.
\end{proof}

When $N=0$ at the constant direction the reading is exactly one.
All subsequent estimates involving $\beta$ refer to $N\ge1$.

\section{Coincidences in a random order}\label{sec:collision}

For each fixed list of types in Section~\ref{sec:words} take the
absolute values of the row weights. Denote the resulting positive
measures by $\mu_i$ for $1\le i\le N$. Their product will be denoted
by $\mu$, and integration against these measures just means finite
summation. A row is \emph{repeated} if it has at least two positions
and all of them contain the same letter. Otherwise call it ordinary.
With positive weight, an ordinary row has all letters distinct.
This uses disjointness of the blocks in $\Lcase$, and the special
choice of $\theta$ in $\Scase$. Denote the support of a row, the
set of its letters, by $A_i$.

The small factors in \eqref{eq:amplitude} come from letters used
once. Reusing them removes these factors but imposes restrictions
on the row assignments. We quantify this trade-off by revealing
rows in a uniformly random order. The order is independent of the
letters. We will integrate an upper bound for each fixed order and
estimate its average over orders for each fixed assignment.

\subsection{Why randomise the order?}
Consider $j$ ordinary triples with no free rows and constant
amplitudes. Suppose the rows are paired, with the two triples of each pair
using the same support and the supports of different pairs disjoint. Whichever order is used, the
first member of each pair has no old letters, while the second has
three. Fixing two of the three letters of a row already costs at
most $1/n^2$ for the triple law. It can determine the third letter,
so a bound which charges three independent restrictions would fail.
Charging two restrictions to the second row, and none to the first,
gives the correct total of two restrictions per pair.

Now take a triple whose three letters are each used once elsewhere,
by three different rows. In a bad deterministic order it could have
no old letters. In a uniform order its number of old letters is
uniform on $\{0,1,2,3\}$. Counting at most two of them gives mean
$(0+1+2+2)/4=5/4$, strictly more than one per row. This is the type
of surplus needed to control the rest of the expansion. We must
also account for the choice of which old letters to use, at most
$3N$ candidates for each. The natural cost of such a coincidence is
therefore measured in units of $N/n=\beta^2$. The next estimate
works with this scale for arbitrary patterns of overlaps, including
the additional pair and free rows at nonconstant directions.

\subsection{Local costs}
Each row measure has total mass at most six. For distinct prescribed
letters $x,y$ it satisfies
\begin{align}
 \mu_i(x\in A_i)&\le18/n,&
 \mu_i(x,y\in A_i)&\le36/n^2,\label{eq:marginal}\\
 \mu_i(\text{repeated})&\le6/n,&
 \mu_i(\text{repeated with letter }x)&\le6/n^2.
 \label{eq:repeated}
\end{align}
Indeed a prescribed position costs at most $6/n$, and two distinct
positions with prescribed contents cost at most $6/n^2$, even if
the prescribed contents agree. This follows from the uniform
pair marginals for triples and \eqref{eq:pairlaw} for pairs.
There are at most three choices of one position and six ordered
choices of two. For a repetition fix the first two positions.
The total mass of a pair row is at most $\sqrt{2\tau}$.

Use a parameter $R$ with
\begin{equation}\label{eq:R}
 1\le R\le N,\qquad R\beta\le1/48,\qquad
 R\sqrt{2\tau}\le1 .
\end{equation}
Its purpose is to make the final series in the number of active
rows summable. We choose it large and constant for large $N$.
To handle exceptional amplitudes set
\begin{equation}\label{eq:shrink}
 D'_x=\frac{D_x}{1+R\tau/\beta},\qquad
 W_x=\beta+D'_x,\qquad U_x=\beta+R D'_x .
\end{equation}
These numbers are local to the row estimates. In particular $U_x$
is a scalar, distinct from the polynomial $U$ in
\eqref{eq:polynomials}. From \eqref{eq:defect} we get
$\sum_x D'_x\le24n\beta/R$, also for $\tau=0$. Since at most $3N$
letters can be isolated,
\begin{equation}\label{eq:shrink-cost}
 \prod_{x\in I}(\beta+D_x)\le
 \exp(3R\beta n\tau)\prod_{x\in I}W_x .
\end{equation}
Indeed each ratio is at most $1+R\tau/\beta$ and $N=\beta^2 n$.

Fix an order and let $E$ be the set of letters seen strictly before
the current row. A letter in $E$ is called old at this step. Put
\[
 P_x=\frac{U_x}{\beta}+\frac{\ind_{\{x\in E\}}}{\beta^2},
 \qquad
 \sum_x P_x\le 3n+24n+3N/\beta^2=30n .
\]
For an ordinary row assign the cost
\begin{equation}\label{eq:cost}
 Q_i=1+\sum_{x\in A_i}P_x+
        \sum_{\substack{x,y\in A_i\\x\ne y}}P_xP_y+
 \begin{cases}
 R & \text{for a pair},\\
 R/\beta^4 & \text{for a triple with an earlier equal support},\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
For a repeated row of letter $x$ use instead
\begin{equation}\label{eq:costrep}
 Q_i=\frac R{\beta^2}\left(1+\frac{\ind_{\{x\in E\}}}{\beta^2}\right).
\end{equation}

\begin{lemma}\label{lem:cost}
For every fixed order,
\[
 \int\prod_i Q_i\,\dif\mu\le (2^{16})^N .
\]
\end{lemma}
\begin{proof}
Whatever the preceding rows, \eqref{eq:marginal} bounds the
integral of the first three terms in \eqref{eq:cost} by
$6+18\cdot30+36\cdot30^2$. The pair supplement costs at most
$R\sqrt{2\tau}\le1$. For the triple supplement, choose any two
distinct letters of each earlier three-element support. A match
must contain both of those letters for some earlier row. Thus its
mass is at most $36N/n^2$ and the supplement costs at most $36R/N$.
By \eqref{eq:repeated} the repeated rows cost at most
\[
 \frac{6R}{n\beta^2}+\frac{6R|E|}{n^2\beta^4}\le24R/N.
\]
The sum is at most $2^{16}$ by \eqref{eq:R}. Integrate successively
in reverse order.
\end{proof}

\subsection{Gains for a fixed assignment}
Write $o_i=|A_i\cap E|$ and $s_i=|A_i\cap I|$. Here $I$ is the
set of isolated letters of the \emph{whole} word. No isolated
letter is old in its row, and repeated rows have $s_i=0$.
Define the exponent
\begin{equation}\label{eq:gain}
 p_i=
 \begin{cases}
 2\min(o_i,2)+\min(s_i,2-\min(o_i,2))&\text{for an ordinary row},\\
 2+2o_i &\text{for a repeated row}.
 \end{cases}
\end{equation}
Let $b_i=1$ in the following cases and zero elsewhere.
\begin{itemize}
\item The row is repeated.
\item It is an ordinary pair with $o_i=0$.
\item It is an ordinary triple with $s_i=3$ or with an earlier
row of equal support.
\end{itemize}

\begin{lemma}\label{lem:pointwise}
For each row, for every assignment of positive weight and every order,
\[
 \beta^{-p_i}R^{b_i}\prod_{x\in A_i\cap I}W_x\le16 Q_i .
\]
\end{lemma}
\begin{proof}
For a repeated row the result follows from \eqref{eq:costrep}.
For an ordinary row use $P_x\ge\beta^{-2}$ for an old letter and
$P_x\ge W_x/\beta$ for an isolated one. Select up to two letters,
taking old letters first, then isolated ones. Their product of $P_x$'s
appears in \eqref{eq:cost}, with the empty product allowed. This
pays for the exponent \eqref{eq:gain} and the selected $W_x$'s.
At most one isolated letter was left out and its $W_x$ is at most
four. This proves the claim if $b_i=0$.

For a pair with no old letter, expand
$R\prod_{x\in A_i\cap I}(1+D'_x/\beta)$. The constant term is paid
by the supplement $R$ and every other term by the single or double
products of $P_x$'s, since $R\ge1$. For a triple with an earlier
equal support, all letters are old and the supplement is exactly
$R/\beta^4$. Finally let $x,y,z$ all be isolated. The inequalities
$R\beta\le1$, $D'_x,D'_y\le3$ give
\[
 R W_x W_y\le5(U_x+U_y).
\]
Indeed expand the left side, bounding $R\beta^2$ by $\beta$,
the two linear terms by $RD'_x+RD'_y$ and the last by $3RD'_x$.
Multiply by $W_z/\beta^2\le U_z/\beta^2$ to conclude.
\end{proof}

\subsection{Averaging over the order}
Write $\E_\pi$ for expectation over a uniform permutation of the
rows. All statements in the next lemma concern a fixed assignment
of letters of positive weight.

\begin{lemma}\label{lem:mean}
For a free row $\E_\pi p_i\ge1$. Every active row satisfies
\[
 \E_\pi p_i\ge2,\qquad
 \E_\pi(p_i+b_i)\ge2+\tfrac16 .
\]
\end{lemma}
\begin{proof}
A letter in an ordinary row which is not isolated occurs in at
least two rows. If it occurs in $l$ rows, it is old with probability
$1-1/l$, since each is equally likely to be first. This gives
the free row bound. Repeated rows already have $p_i\ge2$ and $b_i=1$.

For an ordinary pair, $p_i=2o_i+s_i$, giving mean at least two.
A letter occurring in at least three rows adds at least $1/3$
to this lower bound. Otherwise there are at most two other rows
touching the pair, so with probability at least $1/3$ the pair
comes before all of them, giving $b_i=1$.

For an ordinary triple with one isolated letter,
$p_i\ge1+3o_i/2$ and $\E_\pi o_i\ge1$. With two isolated letters
$p_i=2+o_i$ and $\E_\pi o_i\ge1/2$. With three, $p_i=2$ and $b_i=1$.

Consider a triple with no isolated letter. Now
\[
 p_i=2\min(o_i,2)=2o_i-2\ind_{\{o_i=3\}}\ge4o_i/3.
\]
If a letter occurs in three or more rows then
$\E_\pi o_i\ge2/3+1/2+1/2=5/3$, which suffices. Otherwise each
letter occurs in exactly one other row. If there are at least two
different partner rows, all three letters can be old only when
the present row comes last among itself and all its partners.
That event has probability at most $1/3$. Thus
$\E_\pi p_i\ge3-2/3$. If there is a single partner, the two triples
have equal support and no other row touches it. In this case
$\E_\pi p_i=2$ and $\E_\pi b_i=1/2$.
\end{proof}

\begin{proposition}\label{prop:mix}
Consider a list of $j$ active rows and $f$ free rows, with
$N=j+f>0$. Here $f=h$ away from $\cen$ and $f=0$ at $\cen$.
Under \eqref{eq:R},
\begin{equation}\label{eq:mix}
 \int\prod_{x\in I}W_x\,\dif\mu
 \le (2^{20})^N\beta^{2j+f}R^{-j/6}.
\end{equation}
\end{proposition}
\begin{proof}
Put $p_*=\sum_i p_i$ and $b_*=\sum_i b_i$. By Lemma~\ref{lem:mean},
$\E_\pi p_*\ge2j+f$ and $\E_\pi(p_*+b_*)\ge2j+f+j/6$.
Using $\log(1/\beta)\ge\log R\ge0$, convexity of the exponential
gives
\[
 \E_\pi(\beta^{-p_*}R^{b_*})\ge
 \exp\big(\E_\pi p_*\log(1/\beta)+\E_\pi b_*\log R\big)
 \ge \beta^{-2j-f}R^{j/6}.
\]
Multiply by the product of $W_x$ over isolated letters and apply
Lemma~\ref{lem:pointwise} to each row. Integrate and use
Lemma~\ref{lem:cost} for each order. The factor is
$16^N(2^{16})^N$, as claimed.
\end{proof}

\section{Nonconstant directions}\label{sec:nonconstant}

We now fix all the small parameters. Their sizes serve only to
keep the bounds uniform. Set
\begin{equation}\label{eq:choices}
 B=2^{128},\qquad M=B^{12},\qquad
 \alpha=\frac1{3(48M)^2},\qquad \eps=\frac{\alpha}{10^8}.
\end{equation}
Use $R=M$ when $N\ge M$, and $R=1$ when $1\le N<M$.
These choices precede $n,k$ and the square, array or system.
For every retained list with $N>0$,
\[
 \beta^2=N/n\le3\alpha,\qquad
 R\beta\le1/48,\qquad R\sqrt{2\tau}\le M\sqrt{2\eps}\le1 .
\]
Thus \eqref{eq:R} holds. Large constants in the final $O$ estimates
are harmless because $M$ is absolute.

\begin{proposition}\label{prop:nonconstant}
If $0\le k<m$, $u\in\caps\setminus\{\cen\}$ and
$d_0=\min(h,4)$, then
\[
 \left|\pair{\Pi_u G_k}{Q}\right|=O(n^{-d_0/2})
\]
with an absolute constant.
\end{proposition}
\begin{proof}
Here $h\ge3$, and a retained list of $j$ active rows has $N=j+h$.
If none is retained the assertion is immediate. Otherwise
$N\le3q$ and
\[
 3(k-j)=bn-h-3j\ge n-3N,\qquad k-j\ge n/4 .
\]
Thus the factor introduced by \eqref{eq:shrink-cost} is absorbed
by the parallel terms, since
\begin{equation}\label{eq:absorb}
 \lambda^{k-j}\exp(3R\beta n\tau)
 \le\exp\bigl(-(k-j)\tau+3R\beta n\tau\bigr)\le1 .
\end{equation}
Combine Lemma~\ref{lem:amplitude}, \eqref{eq:shrink-cost} and
Proposition~\ref{prop:mix}. Summing over at most $4^j$ lists of
types, the absolute contribution at $j$ is bounded by
\begin{equation}\label{eq:jbound}
 4^j\binom{k}{j}\,2^{44N}\beta^{2j+h}R^{-j/6}.
\end{equation}
The factor for choosing the rows satisfies
\[
 \binom{k}{j}\beta^{2j}\le(1+\beta^2)^k\le\e^N\le4^N .
\]
For the free rows we have, since $B\beta\le1$,
\[
 n^{d_0/2}(B\beta)^h
   =B^{d_0}N^{d_0/2}(B\beta)^{h-d_0}
   \le B^4 4^N .
\]
It follows from $4^j 2^{44N}4^{2N}2^j\le B^N$ that
\eqref{eq:jbound} is at most
\[
 n^{-d_0/2} B^4\,2^{-j}B^j R^{-j/6}.
\]
For $N\ge M$ the last two factors $B^j R^{-j/6}$ give $B^{-j}$.
For $N<M$ they are bounded by $B^M$. The geometric sum over $j$
proves the result.
\end{proof}

After summing over at most $2n$ directions the bound becomes
$O(n^{-1/2})$ for three uncovered vertices and $O(n^{-1})$
for four or more. The saving comes from the actual free rows of
the expansion. For a full size with $h=0$ the argument would
supply no such saving.

\section{The constant direction}\label{sec:constant}

At $\cen$ every amplitude is one, $\lambda=1$, and the pair terms
vanish. A list consists of $j$ independent ordered triples of law
$p$. The cut-off is $j\le J$, where
\[
 J=q\quad\text{in }\Lcase,\qquad J=\lfloor q/3\rfloor
          \quad\text{in }\Scase.
\]
We can take all $j$ from zero to $J$ if $\binom kj=0$ for $j>k$.
For $j\ge1$ put $N=j$ and keep the choices \eqref{eq:choices}.
Recall that $\Phi$ is the product of the readings of the words,
and $\Phi_0$ is obtained by setting $v=1$.

Two kinds of components of the list will contribute to leading order.
\begin{itemize}
\item A diagonal row $(x,x,x)$ such that no other row uses $x$.
\item Two ordinary rows with the same three-element support such
that no other row meets that support.
\end{itemize}
Call the rows in these components principal, and write $u_0$ for
the number of remaining rows. For $u_0=0$ all these components
are disjoint. At $v=1$ a letter of positive multiplicity $d$ gives
$(-1)^{d-1}(d-1)$ by \eqref{eq:readword}. Thus a diagonal component
contributes $2$ and a pair contributes $(-1)^3=-1$.
For example, one isolated pair of equal supports gives three
factors $1-2v$. In $\Lcase$ these are read independently in the
three blocks and give $(-1)^3$ exactly. In $\Scase$ the same
functional reads all three factors together, giving
\[
 \MM((1-2v)^3)=1-6+\frac{12n}{n-1}
                           -\frac{8n^2}{(n-1)(n-2)}
                  =-1+O(1/n).
\]
Also a single diagonal row has factor $-1+3v$ and gives $2$
exactly. In a list of many components the factors in a common
block are coupled by $\MM$. Evaluating at one removes this
dependence. We first show that replacing $\Phi$ by
$\ind_{\{u_0=0\}}\Phi_0$ costs $O(1/n)$ in the entire sum.

\subsection{The extra power of \texorpdfstring{$1/n$}{1/n}}
The loss of one factor $\beta$ would give only order $n^{-1/2}$
for fixed $j$. Parity in \eqref{eq:parity} permits the gain of
two such factors even if just one row is nonprincipal.

\begin{lemma}\label{lem:extra}
With $\mu$ the product law of $j$ triples, for $1\le j\le J$,
\begin{equation}\label{eq:extrabound}
 \binom kj\int\left|\Phi-\ind_{\{u_0=0\}}\Phi_0\right|\,\dif\mu
        \le \frac{C j^2\,2^{-j}}{n}
\end{equation}
for an absolute $C$.
\end{lemma}
\begin{proof}
Fix an assignment of positive weight. As in
Section~\ref{sec:collision} let $s_0$ be the total number of isolated
letters and $o_i$ the number of old letters in row $i$.
For an order of exposure put
\[
 m_i=\begin{cases}
       \min(o_i,2)&\text{ordinary row},\\
       1+o_i&\text{diagonal row},
      \end{cases}
 \quad m_*=\sum_i m_i,\qquad
 l=\lceil s_0/2\rceil+\ind_{\{u_0=0\}} .
\]
Let $g$ count the diagonal rows and the ordinary rows with an earlier
equal support. Each principal pair supplies one such count, and
each principal diagonal supplies one, so
\begin{equation}\label{eq:g}
 g\ge (j-u_0)/2 .
\end{equation}
With $D'_x=0$, the costs \eqref{eq:cost} and \eqref{eq:costrep}
satisfy
\begin{equation}\label{eq:payconstant}
 \prod_i Q_i\ge R^g\beta^{-2m_*}.
\end{equation}
Indeed old letters each supply $\beta^{-2}$ up to two, and
an earlier equal support gives three old letters and a supplement
$R/\beta^4$.

We claim
\begin{equation}\label{eq:surplus}
 \E_\pi(2m_*+s_0)\ge 2j+u_0/6 .
\end{equation}
For an ordinary row, $2m_i+s_i\ge p_i$ in \eqref{eq:gain}.
The proof of Lemma~\ref{lem:mean} gives mean at least $2+1/6$
for this quantity unless all three letters are isolated or the row
belongs to a disjoint pair of equal supports. In the first exception
$2m_i+s_i=3$, and in the second its mean is two.
For a diagonal, $2m_i=2+2o_i$ and its letter is old with probability
at least $1/2$ if any other row uses it. This proves
\eqref{eq:surplus}.

Consider the even integer
\[
 G=2m_*+2l-2j.
\]
It satisfies $G\le6j$, since $m_*\le2j$, $s_0\le3j$ and
$s_0=0$ when $u_0=0$. Its mean is at least
$u_0/6+2\ind_{\{u_0=0\}}$. We will use the lower bound
\begin{equation}\label{eq:surplusavg}
 \E_\pi(R^g\beta^{-G})\ge
          \frac1{36j}\,\beta^{-2}R^{j/12}.
\end{equation}
If $u_0\ge24$, then $\E_\pi G\ge2+u_0/12$. Jensen's inequality,
\eqref{eq:g} and $1/\beta\ge R$ give the assertion since
$(j-u_0)/2+u_0/12\ge j/12$. If $u_0<24$, the mean of $G$
is at least $1/6$. As $G$ is even and at most $6j$,
$\PP_\pi(G\ge2)\ge1/(36j)$. Also $R^g\ge R^{j/12}$ in this case.
This is immediate for $j<M$ where $R=1$, and follows from
\eqref{eq:g} for $j\ge M$.

By \eqref{eq:parity} the absolute error for this assignment is
at most $2^{24j}\beta^{2l}$. Since
$\beta^{-2m_*}=\beta^{2l-2j}\beta^{-G}$,
\eqref{eq:payconstant} and \eqref{eq:surplusavg} give
\[
 \beta^{2l}\le36j\,\beta^{2j+2}R^{-j/12}
                         \E_\pi\prod_i Q_i .
\]
Integrate, use Lemma~\ref{lem:cost}, and multiply by $\binom kj$.
As $\binom kj\beta^{2j}\le4^j$ and $\beta^2=j/n$, the result is
at most
\[
 \frac{36j^2}{n}\,2^{42j}R^{-j/12}.
\]
For $j\ge M$, $R^{1/12}=B=2^{128}$. The finite remaining range
is covered by increasing the absolute constant in
\eqref{eq:extrabound}.
\end{proof}

\subsection{The signed sum}
Let $\nu(A)$ denote the mass of one row with support $A$, summed
over orders of its letters. The nonzero supports have size one
or three. Set
\[
 d(A)=2\nu(A)\ind_{\{|A|=1\}},\qquad
 p_2(A)=\nu(A)^2\ind_{\{|A|=3\}} .
\]
Here the sign of a pair of rows has been kept out of $p_2$.
There are constants $a_0,b_0$ as follows, with $b_0$ allowed to
depend on the array,
\begin{equation}\label{eq:ab}
 \begin{array}{c|cc|cc}
     &a_0&b_0&\sum_A d(A)&\sum_A p_2(A)\\ \hline
 \Lcase&0&\kappa&0&\kappa/n^2\\
 \Scase&2&6&2/n&6(1-1/n)/n^2 .
 \end{array}
\end{equation}
Indeed a Latin support has one letter in each block and determines
the ordered triple. In $\Scase$ each diagonal has mass $1/n^2$,
and each of the $n(n-1)/6$ triple supports has mass $6/n^2$.
This accounts for both the factor six and the factor $1-1/n$.

For $l,r\ge0$ let $D_{l,r}$ be the sum of products of $l$ weights
$d$ and $r$ weights $p_2$ over ordered choices of these supports,
all mutually disjoint. Allow $D_{0,0}=1$. Write
$[k]_j=k!/(k-j)!$ for $j\le k$ and $[k]_j=0$ for $j>k$.
For $j=l+2r$ the number of partitions of $j$ labelled rows into
$l$ singletons and $r$ unordered pairs is $j!/(l!2^r r!)$.
Within each partition we may order equal-sized parts by their least
row to use $D_{l,r}$. The principal sum including $j=0$ is therefore
\begin{equation}\label{eq:principal}
 \sum_{\substack{l,r\ge0\\j=l+2r\le J}}
      \frac{(-1)^r [k]_j}{l!\,2^r r!}\,D_{l,r}.
\end{equation}

\begin{lemma}\label{lem:principal}
The expression \eqref{eq:principal} equals
\[
 \exp\left(a_0\frac kn-\frac{b_0}{2}\frac{k^2}{n^2}\right)
                 +O(1/n)
\]
uniformly for $0\le k\le m$.
\end{lemma}
\begin{proof}
Scale the weights to $\widetilde d=n d$ and
$\widetilde p=n^2 p_2$. Each has mass at most six by
\eqref{eq:ab}. The mass on supports meeting a fixed letter is at most
$18/n$ for either weight. For $\widetilde d$ this follows directly.
For $\widetilde p$, use $\nu(A)\le6/n^2$ and the fact that a row
touches the letter with probability at most $3/n$.
For any two specified components the mass of intersecting choices
of their supports is at most $6\cdot3\cdot18/n$, by first summing
over the possible second supports for each first support.
There is no division by the mass of an individual component.

Dropping disjointness and using the union bound over component pairs
now costs at most $C_1^j j^2/n$ in the scaled sum for an absolute
$C_1$. Replacing $\sum_A\widetilde p(A)$ by $b_0$ costs at most
$r6^r 6^l/n$ by \eqref{eq:ab} and telescoping. Thus for $j\ge1$
and some absolute $C_2$,
\begin{equation}\label{eq:replace}
 \left|n^j D_{l,r}-a_0^l b_0^r\right|\le C_2^j j^2/n .
\end{equation}
Zeroth powers are one, also when the base is zero.

The difference $k^j-[k]_j$ counts noninjective lists of length $j$
on $k$ letters. For $j\ge2$ it is at most $\binom j2 n^{j-1}$ by
specifying two equal positions. This holds also for $j>k$, and
the difference is zero for $j=0,1$. Since $0\le k\le n$,
\eqref{eq:replace} gives
\[
 \left|[k]_j D_{l,r}-(k/n)^j a_0^l b_0^r\right|
       \le C_3^j j^2/n
\]
for a fixed $C_3$. The sum of $C_3^{l+2r}(l+2r)^2/(l!\,2^r r!)$
over $l,r$ is finite, by the exponential series. Hence these
replacements cost $O(1/n)$ after summation.

Finally the omitted terms with $l+2r>J$ in the resulting
exponential series have absolute sum $O(1/(J+1))$. Indeed insert
the upper bound $(l+2r)/(J+1)$ for the indicator and use the same
convergence. As $J+1\ge\alpha n/3$, the cost is $O(1/n)$.
The double sum without the cut-off factors into the two exponential
series with arguments $a_0 k/n$ and $-b_0 k^2/(2n^2)$.
\end{proof}

Combining the two lemmas, including the exact empty word, proves
\begin{equation}\label{eq:constant}
 \pair{\Pi_{\cen}G_k}{Q}=
 \exp\left(a_0\frac kn-\frac{b_0}2\frac{k^2}{n^2}\right)+O(n^{-1}).
\end{equation}
In particular the square of the array entries enters only through
the mass of equal supports in \eqref{eq:ab}.

\section{Proof of the counting estimates}\label{sec:finish}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:weighted}]
Choose the parameters in \eqref{eq:choices}. By
Lemma~\ref{lem:read} and Proposition~\ref{prop:expansion} the ratio
we seek is a sum over $\caps$ up to an error $O(1/n)$. This uses
a fixed threshold for $n$ since $\alpha$ is now fixed. By
\eqref{eq:constant} and \eqref{eq:ab} the term at $\cen$ is
\[
 \begin{cases}
  \exp(-\kappa k^2/(2n^2))+O(1/n)&\text{in }\Lcase,\\
  \exp(2k/n-3k^2/n^2)+O(1/n)&\text{in }\Scase .
 \end{cases}
\]
For $k<m$ there are $h\ge3$ free positions. By
Propositions~\ref{prop:cover} and~\ref{prop:nonconstant} the sum
of the absolute values of all other terms is
$O(n^{1-\min(h,4)/2})$. Adding the errors gives
$O(\Delta(n,h))$ in both ratios. The exponentials are at least
$\e^{-1/2}$ and $1$, respectively, so the relative bounds follow
with absolute constants. Taking a maximum of the constants and
thresholds gives the simultaneous assertion. The graph of a Latin
square is the special case $\kappa=1$ described in the introduction.
\end{proof}

\leanSection
\aiSection

\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}